\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,tikz,xcolor,microtype,fancyhdr}
\definecolor{ink}{HTML}{101010}
\definecolor{rust}{HTML}{444444}

\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink,citecolor=ink,
pdftitle={Opera: From prime windows to Dirichlet GRH via an arithmetic interval inequality},
pdfauthor={Karl Spencer-Buff and Michael Körner},pdfsubject={Finite prime sums and one-sided detection of singularities}]{hyperref}

\newcommand{\act}[3]{\clearpage\pdfbookmark[1]{#3}{sec#1}{\color{rust}\small\textsc{#1 \qquad #2}}\par\vspace{2pt}{\LARGE\color{ink}#3}\par\medskip}
\newcommand{\sub}[1]{\par\medskip\textbf{#1}\quad}
\newcommand{\legend}[2]{\par\begingroup\small\color{ink}\textbf{Figure #1.}\enspace #2\par\endgroup}
\newcommand{\plate}[3]{\includegraphics[width=#1\linewidth,height=#2,keepaspectratio]{#3.pdf}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\half}{\tfrac12}
\newcommand{\e}{\mathrm e}
\newcommand{\Z}{\mathbb Z}

\newcommand{\pplus}[1]{\bigl(#1\bigr)_+}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1
\pdftrailerid{}\fi
\newcommand{\RR}{\mathbb R}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\hd}[1]{\par\smallskip\textbf{#1.}\enspace}
\newcommand{\ind}{\mathbf1}
\newcommand{\partx}[2]{\clearpage\pdfbookmark[0]{#1}{part#2}}

\begin{document}
	\thispagestyle{empty}
	\pdfbookmark[0]{Opera}{Opera}
	{\small\textsc{Quartett \quad / \quad Overture \quad / \quad Arie \quad / \quad Recitative}\hfill 20 December 2026}
	\par\smallskip\hrule\vspace{12pt}
	{\fontsize{38}{40}\selectfont Opera}\par
	{\LARGE From prime windows to Dirichlet GRH\\[2pt]via an arithmetic interval inequality}\par
	\medskip
	{\large Karl Spencer-Buff \qquad Michael K\"orner}\par
	\bigskip
	\textbf{Abstract.}
	We turn a one-sided comparison of two intervals into bounds for signed prime sums with their original cutoffs. The key step is to invert a difference operator on a lattice. Assuming the two-interval case of Liu's Theorem 2.1 (\href{https://hexagonmath.org/2612.02752v1}{Hexagon 2612.02752v1}) for arbitrarily large fixed factorial moduli, we deduce Dirichlet GRH and an affine asymptotic at every fixed factorial stage. A separate test uses only primes in windows centred at squares.
	\par\medskip
	\centerline{\plate{1}{58mm}{quartet_helix}}
	\legend{1}{For a model quartet, the two heights produce opposite rotations. Their midpoint has the signed profile $\cosh(\delta u)\cos(\gamma u)$ at logarithmic time $u$. Here $\delta=1/4$ and $\gamma=3$.}
	\medskip
	\textbf{Provenance.} Our proof transfers a one-sided window bound to signed tests with the original prime cutoffs. The interval comparison is an external hypothesis \cite[Theorem 2.1]{liu}. We do not prove the underlying spectral height estimates \cite{height}.
	\vfill
	\hrule\smallskip
	{\small Correspondence \quad\href{mailto:karl-kenneth.spencer-buff@tu-ilmenau.de}{karl-kenneth.spencer-buff@tu-ilmenau.de}\hfill
		\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}
	
	\clearpage
	\pdfbookmark[0]{The main theorem and the proof path}{map}
	{\LARGE The main theorem and the proof path}\par
	\sub{Main theorem (conditional transfer).}
	Assume (7) of \S11 for $Q=a!$ on a cofinal set of stages, that is, for arbitrarily large fixed integers $a\ge3$. At each such stage fix one $0<h\le1/10$ and a finite $K$ covering the prime divisors of $Q$. Require (7) for every reduced class $l$ and every $y>h$ with a constant independent of $l,y$.
	Then every zero $\rho$ of a Dirichlet $L$-function in $0<\Re\rho<1$ satisfies $\Re\rho=1/2$. Moreover, for \emph{every} integer $a\ge3$, with $q=a!$, the sum (2) satisfies
	\[
	S_{a,N}=\frac{m_q(1/2)+\frac12\#\{\chi\bmod q:\chi^2=1\}}{a+1/2}\,N
	+B_a+O_a(\theta_a^N).
	\]
	Here $B_a\in\RR$ and $0<\theta_a<1$ may depend on the stage. The principal character includes the zeta case.
	
	\sub{A small example.}
	At stage $3$ the modulus is $6$. The prime $7$ first enters in the third row. A proof for an uncut series must account for the two omitted contributions before it can apply to the observed sum. At stage $11$ this distinction involves a modulus of $39\,916\,800$. In either case the same strict integer inequality in \S02 decides admission.
	
	\medskip
	\begin{center}\small
		\begin{tabular}{@{}llp{89mm}@{}}\toprule
			Sections&Part&Question answered\\\midrule
			01--03&Quartett and Overture&Why does an all-orders estimate at cofinally many fixed stages suffice?\\[3pt]
			04--10&Arie&How can positive Laguerre readings recover a radial growth rate despite cancellation?\\[3pt]
			11--15&Recitative&How does the interval comparison bound signed tests and give the main theorem?\\[3pt]
			16--17&One weight&Can a single real score in each modulus retain every zero?\\[3pt]
			18--20&Polarisation&What do a marked entry, a Gaussian ratio and a positive trace remember?\\[3pt]
			21--28&Uniformity&Which boundary conditions and stage factors are necessary for a common bound?\\\bottomrule
		\end{tabular}
	\end{center}
	\sub{The short route.}
	Sections 01--03 give an equivalence. Sections 11--15 transfer (7) to the required estimate. The empty window at $-\infty$ fixes one boundary mode. The prime number theorem in progressions fixes the other at $+\infty$. Section 16 bypasses this inversion. Sections 18--20 give independent spectral diagnostics. Estimate (10) uses the multi-label hypothesis of \S22. Estimates (11) and (12) use the zero-location conclusion of \S15.
	\par\medskip
	The five figures and the two prime criteria develop the first edition \cite{opera}. All zero multiplicities in this paper count the entire family at the indicated modulus unless an individual character is specified.
	\partx{I. Quartett and Overture. Factorial windows}{1}
	\act{01}{Quartett}{A trace that remembers the first power}
	Fix an integer $q\ge1$. Write $G=(\Z/q\Z)^\times$ and $\phi=|G|=\varphi(q)$, with the trivial group for $q=1$. Sum over all Dirichlet characters modulo $q$, including imprimitive ones. Let $\mathcal R_q$ be the set of distinct zeros in $0<\Re s<1$ of their $L$-functions. The multiplicity $m_q(\rho)$ is the sum of their orders at $\rho$.
	
	\begin{minipage}[c]{.57\linewidth}
		At $u=\log x$ the four model powers $x^{\rho-1}$ with $\rho=\half\pm\delta\pm\ii\gamma$ have sum
		\[
		4\e^{-u/2}\cosh(\delta u)\cos(\gamma u).
		\]
		To see how a prime measurement weights a mode, let $T_p$ act on the regular representation of $G$ by multiplication by $p$ for $p\nmid q$. Its $k$th power fixes every basis element when $p^k\equiv1\bmod q$ and fixes none otherwise.
	\end{minipage}\hfill
	\begin{minipage}[c]{.39\linewidth}
		\centering\plate{1}{55mm}{quartet_trajectories}
		\legend{2}{Before rescaling, both pairs approach the axis. At $u=6$ their radii differ by a factor $\e^3$.}
	\end{minipage}
	
	\sub{Lemma 1.}
	For $\Re s>1$ define the first-power transform
	\begin{equation}
		F_q(s)=\frac{1}{s-1}-\phi\sum_{p\equiv1\bmod q}\frac{\log p}{p^s}.
		\tag{1}
	\end{equation}
	It continues meromorphically to $\Re s>1/3$. Its poles in $\Re s>1/2$ are exactly the members of $\mathcal R_q$ there. Each pole is simple with residue $m_q(\rho)>0$.
	
	\emph{Proof.}
	Write $L_\chi=L(s,\chi)$ when the argument is understood. Orthogonality in the Euler products gives
	\begin{align*}
		F_q(s)&=\frac1{s-1}+\sum_\chi\frac{L'_\chi}{L_\chi}(s)
		-\sum_\chi\frac{L'_{\chi^2}}{L_{\chi^2}}(2s)+H_q(s),\\
		H_q(s)&=\sum_{p\nmid q}\sum_{j\ge1}\tr(T_p^{2j+1})(\log p)p^{-(2j+1)s}.
	\end{align*}
	The primes are rational and each derivative is in the function's own argument. For $p\nmid q$ the coefficient of $\tr(T_p^k)(\log p)p^{-ks}$ in the three sums is
	\[
	-1+\ind_{\{2\mid k\}}+\ind_{\{k\text{ odd},\,k\ge3\}}=-\ind_{\{k=1\}}.
	\]
	Thus $H_q$ restores only odd higher powers. It converges locally absolutely for $\Re s>1/3$. The principal pole cancels at one. Nonvanishing on $\Re s=1$ and nonvanishing of the extra finite Euler factors for $\Re s>0$ leave just the stated poles to the right of $1/2$ \cite{dav}. Their residues add.\hfill$\square$
	
	\act{02}{Overture}{What a fixed prime window can see}
	Set $a\ge3$ integral, $q=a!$, $c=a+1$, $R=a+1/2$, $r=R/a$, $\beta=a/2$ and $b=R/\beta$. The $j$th row admits the primes at most
	\[
	X_j=1+\left\lceil\left[\frac{\phi}{\beta^2}(j+1)b^j\right]^{1/\beta}\right\rceil .
	\]
	This choice retains the actual first row in which a prime enters. For $N\ge1$ put
	\begin{equation}
		S_{a,N}=2(r^N-1)-\phi\sum_{j=0}^{N-1}
		\sum_{\substack{p\equiv1\bmod q\\p\le X_j}}
		\frac{\log p}{p^c}\frac{(R\log p)^j}{j!}.
		\tag{2}
	\end{equation}
	For $p\ge2$ the cutoff is exactly $(p-2)^a<[\phi(j+1)b^j/\beta^2]^2$. The strict comparison is important when the latter bound is a perfect power.
	
	\sub{Theorem 2.}
	At fixed $a$ the following three properties are equivalent.
	\begin{enumerate}
		\item[(i)] There are constants $C,K,T\ge0$ such that $S_{a,N}\le C+KN$ for every $N\ge T$.
		\item[(ii)] No $\rho\in\mathcal R_q$ lies in $|c-\rho|<R$.
		\item[(iii)] $S_{a,N}=(h_q/R)N+O_a(1)$ where
		$h_q=m_q(1/2)+\tfrac12|\{\chi:\chi^2=1\}|$.
	\end{enumerate}
	Here and below the multiplicity at a regular point is zero. In (iii) the symbol $1$ in the character group denotes the principal character.
	
	\sub{The discarded tail.}
	Expansion at $z=0$ gives the identity of analytic germs
	\begin{equation}
		\sum_{N\ge1} S_{a,N}z^{N-1}=\frac{F_q(c-Rz)+E_a(z)}{1-z},
		\qquad [z^j]E_a=\phi\!\!\!\sum_{\substack{p\equiv1\bmod q\\p>X_j}}
		\frac{\log p}{p^c}\frac{(R\log p)^j}{j!}.
		\tag{3}
	\end{equation}
	In fact $2(r-1)=1/a$ and removing a subtracted term adds its mass. With $\tau=7\beta/6$, use $(\tau\log m)^{j+1}\le(j+1)!\,m^\tau$ and sum over all integers beyond $X_j$. Integration gives
	\[
	0\le[z^j]E_a\le\frac{\phi(j+1)(R/\tau)^j X_j^{-(a-\tau)}}{\tau(a-\tau)}
	\le\frac{36}{35}(\phi/\beta^2)^{1/6}(j+1)^{1/6}
	[(6/7)b^{1/6}]^j .
	\]
	Since $b\le7/3<(7/6)^6$, this error is holomorphic past the closed unit disk.
	
	\sub{First entry at modulus six.}
	For $a=3$ the first three ceilings give $X_0=2$, $X_1=4$ and $X_2=7$. The prime $7$ first appears at row $2$. Its contribution at $N=3$ is $(\log 7)(R\log 7)^2/7^4$ after including $\phi=2$. Counting it retrospectively in rows $0$ and $1$ would change the statistic.
	
	\act{03}{Overture}{A sign at the first singularity}
	\emph{Proof of Theorem 2.}
	Suppose (ii). At $s=1/2$ the residue of $F_q$ is $h_q$. The second term in $h_q$ comes from the poles of principal factors at $2s=1$, each contributing $1/2$ after the change of variable. The principal part in (3) at $1$ is $h_q/(R(1-z)^2)+b_0/(1-z)$ for some $b_0$. Every other boundary pole is simple. Subtract the finitely many principal parts. The remainder is holomorphic on a slightly larger disk, so the double pole contributes $(h_q/R)N$ and the other terms are bounded. This proves (iii) and hence (i).
	
	Now suppose (i). With $P(z)=\sum_{1\le N<T}(S_{a,N}-C-KN)_+z^{N-1}$ the germ
	\[
	P(z)+\frac{C}{1-z}+\frac{K}{(1-z)^2}-
	\frac{F_q(c-Rz)+E_a(z)}{1-z}
	\]
	has nonnegative Taylor coefficients. If (ii) fails, the radius of convergence is $t<1$. By Pringsheim's theorem \cite{fs} the real point $t$ is singular. Since $t<1$ and $E_a$ extends past the closed disk, a regular $F_q$ at $c-Rt$ would make the germ regular at $t$. Lemma 1 thus forces a pole with $m_q(c-Rt)>0$. The singular part is
	\[
	-\frac{m_q(c-Rt)}{R(1-t)(t-z)} .
	\]
	As $z\uparrow t$ on the real axis this tends to minus infinity. This contradicts nonnegativity and proves (ii).\hfill$\square$
	
	\begin{minipage}[c]{.40\linewidth}
		\centering\plate{1}{49mm}{sign_conflict}
		\legend{3}{An analogous Mellin transform with nonnegative integrand cannot tend to minus infinity at its real abscissa. In (3) the approach is from the left in $z$.}
	\end{minipage}\hfill
	\begin{minipage}[c]{.55\linewidth}
		\textbf{Corollary 3.} Property (i) at arbitrarily large fixed stages is equivalent to the critical-line assertion for all Dirichlet characters. Indeed, a zero $\rho=1/2+u+\ii\gamma$ with $u>0$ lies in the disk as soon as
		\[
		2Ru>u^2+\gamma^2 .
		\]
		Its character induces to all sufficiently large factorial moduli. The extra factors are nonzero there. Reflection supplies the other half of the strip. The converse follows directly from (ii).
	\end{minipage}
	
	\sub{The order of choices.}
	Fix $a$ before taking the entire tail in $N$. With a moving stage even zero prime mass passes arbitrarily long initial tests since $2(r^N-1)\le 2(\e^{N/(2a)}-1)$. For any finite range of $N$ the right side tends to zero as $a$ increases.
	\partx{II. Arie. Laguerre coefficients}{2}
	\act{04}{Arie}{From a tangent disk to the half-plane}
	Return to an arbitrary fixed $q$. The disk in Theorem 2 misses points far up the strip. A second coordinate covers the entire half-plane in one step. Write
	\[
	s(z)=\frac{3}{1+z}-1=\frac12+\frac32\frac{1-z}{1+z},
	\qquad \xi_\rho=\frac{2-\rho}{1+\rho},\qquad
	\lambda_\rho=-\frac1{\xi_\rho}=\frac{1+\rho}{\rho-2}.
	\]
	Thus $s(\xi_\rho)=\rho$ and $|\xi_\rho|<1$ exactly when $\Re\rho>1/2$.
	The two radii are reciprocal under reflection since $\lambda_{1-\bar\rho}=1/\bar\lambda_\rho$. The minus sign in $\lambda_\rho$ records a half-turn. We use $\lambda_\rho$ for the drawings and $\xi_\rho$ for the Taylor coefficients.
	
	\begin{center}
		\plate{.48}{62mm}{laguerre_twist}\hfill\plate{.48}{62mm}{laguerre_spiral}
	\end{center}
	\legend{4}{The vertical coordinate on the left counts orders. On the right each pair of points lies on a common ray. For $\rho=3/4+3\ii$ and its reflection the radii at order $d$ are $(193/169)^{\pm d/2}$. The dashed circle has radius one.}
	
	\sub{A single mode.}
	With $L_{n-1}^{(1)}(y)=\sum_{j=0}^{n-1}\binom n{j+1}(-y)^j/j!$ and $\Re\rho<2$, integrate the polynomial term by term. The integral of $y^j\e^{-(2-\rho)y}$ is $j!/(2-\rho)^{j+1}$. Hence
	\[
	3\int_0^\infty \e^{-(2-\rho)y}L_{n-1}^{(1)}(3y)\dd y
	=\sum_{j=1}^n(-1)^{j-1}\binom nj\left(\frac3{2-\rho}\right)^j
	=1-\lambda_\rho^n .
	\]
	This explains why the associated Laguerre polynomial generates the same radial measurement. It does not justify summing an integral over infinitely many zeros. We avoid that interchange by working with the meromorphic function (1) on compact subdisks.
	
	\act{05}{Arie}{A finite prime sum at every order}
	For every integer $n\ge1$ define the real number
	\begin{equation}
		C_{q,n}=2^n-(-1)^n-
		3\phi(-1)^{n-1}\!\!\sum_{\substack{p\le32^n\\p\equiv1\bmod q}}
		\frac{\log p}{p^2}L_{n-1}^{(1)}(3\log p).
		\tag{4}
	\end{equation}
	Let $d_q=1$ if no $\rho\in\mathcal R_q$ has $\Re\rho>1/2$. Otherwise let $d_q$ be the smallest $|\xi_\rho|<1$. It is attained and positive by discreteness on compact subdisks and regularity at $s(0)=2$. Write $v_+=\max(v,0)$ for real $v$.
	
	\sub{Theorem 4.}
	For every function $g$ on the positive integers with positive integer values and $g(L)\to\infty$,
	\begin{equation}
		\boxed{\quad\lim_{L\to\infty}\ \max_{1\le k\le g(L)}
			\frac{\log(1+\pplus{C_{q,kL}})}{kL}=\log(1/d_q).\quad}
		\tag{5}
	\end{equation}
	If $d_q<1$, let $M$ count distinct nearest points and $W$ their total multiplicity. For all sufficiently large $L$ some $1\le k\le 2M$ satisfies
	\[
	C_{q,kL}\ \ge\ \frac{W}{2M(2M-1)}\,d_q^{-kL}.
	\]
	If $d_q=1$, the absolute bound $|C_{q,n}|\ll\phi\sqrt n\log(2qn)$ holds with an absolute constant. In both cases $\limsup_{n\to\infty}\pplus{C_{q,n}}^{1/n}=1/d_q$.
	
	\sub{The coefficient identity.}
	Let $a_n=[z^{n-1}](-s'(z))F_q(s(z))$. The rational term is $3/((1+z)(1-2z))=1/(1+z)+2/(1-2z)$. The binomial series gives
	\[
	(1+z)^{-2}\exp(Xz/(1+z))=\sum_{m\ge0}(-z)^m L_m^{(1)}(X).
	\]
	Thus $a_n$ is (4) without the cutoff. On $|z|=1/8$ we have $\Re s(z)\ge5/3$. With $Y=32^n$ the omitted series converges uniformly and Cauchy's bound gives
	\[
	|a_n-C_{q,n}|\le 3\phi(8/7)^2 8^{n-1}
	\int_Y^\infty\frac{\log u}{u^{5/3}}\dd u
	\ll\phi(n+1)2^{-n/3}.
	\]
	The coefficient error therefore defines a function holomorphic beyond the unit circle. The cutoff here differs from the row cutoff in (2).
	
	\act{06}{Arie}{Why equal radii cannot suppress every reading}
	Suppose $d=d_q<1$. At a nearest point $\xi$ the principal part of $-s'F_q(s)$ in the $z$ coordinate is $m_q(\rho)/(\xi-z)$. The sign follows from the minus in front of $s'$. Choose $d<d'<1$ so that no further pole lies in $|z|\le d'$. Subtract the principal parts and apply Cauchy's estimate. With $\xi_j=d\bar u_j$, $|u_j|=1$ and $m_j=m_q(\rho_j)$,
	\begin{equation}
		d^n C_{q,n}=\sum_{j=1}^M m_j u_j^n+O_q((d/d')^n).
		\tag{6}
	\end{equation}
	Conjugation permutes these phases and preserves their weights. The leading sum is real.
	
	\sub{A finite power-sum lemma.}
	For fixed $L$ form $P(k)=\sum m_j u_j^{kL}$. Use vectors with coordinates $\sqrt{m_j/W}\,u_j^{hL}$ for $0\le h\le2M$. For a conjugate pair replace its two coordinates by $\sqrt2$ times the real and imaginary parts of one of them. The resulting unit vectors lie in $\mathbb R^M$ and their pairwise inner products are $P(h-h')/W$.
	
	Let $T$ be their Gram matrix, $b=2M+1$ and $\ell$ its largest off-diagonal entry. The sum of all entries is a squared norm and is nonnegative. By the trace and rank inequality and $t^2\le(\ell-1)t+\ell$ on $[-1,\ell]$,
	\[
	\frac{b^2}{M}\le\tr(T^2)
	\le b+(\ell-1)(-b)+b(b-1)\ell=2b+b(b-2)\ell .
	\]
	Consequently $\max_{1\le k\le2M} P(k)\ge W/[M(2M-1)]$. This direct Gram argument is related to power-sum bounds such as \cite[Thm.~1]{and}. The error in (6) tends uniformly to zero over $kL\ge L$. The selected lag proves the lower estimate of Theorem 4. Boundedness of $P$ gives the matching upper exponent in (5) and the root formula for $d<1$.
	
	\sub{Why the lag is chosen after the stride.}
	Give the $M$ roots of $z^M=-1$ equal weights. For stride one the first $M-1$ sums vanish, the $M$th is negative and the first positive sum occurs at $2M$. With $M=2$ every odd stride gives $0,-2,0,2$. This proves sharpness for the phase lemma. No assertion about realization by Dirichlet zeros is needed.
	
	\act{07}{Arie}{Local estimates near the critical line}
	Assume from now through the end of the next section that $d_q=1$. Put $\sigma=\Re s$, $t=\Im s$, $x=\sigma-1/2$ and $G_\chi(s)=(s-1)^{e_\chi}L(s,\chi)$, where $e_\chi$ is one for the principal character and zero otherwise. The continuation in Lemma 1 becomes
	\[
	F_q(s)=H_q(s)+\sum_\chi\left[
	\frac{G_\chi'}{G_\chi}(s)-\frac{G_{\chi^2}'}{G_{\chi^2}}(2s)
	+\frac{e_{\chi^2}}{2s-1}\right].
	\]
	The term $H_q$ is $O(\phi)$ for $\sigma\ge1/2$. Squaring the character in the middle term can create a principal character even when the original one is nonprincipal.
	
	\sub{Counting only nearby zeros.}
	For an integer $h$ set $s_h=2+\ii h$ and $A_h=\log(2q(2+|h|))$. On $|s-s_h|\le7/4$ partial summation gives $|G_\chi(s)|\ll q(2+|h|)^2$. Indeed the sum of character values up to $y$ differs from its period mean times $y$ by at most $2q$. The mean term contributes a multiple of $s/(s-1)$ and the remainder is bounded by $2q|s|/\sigma$ before pole removal. At the centre $|G_\chi(s_h)|\ge\prod_p(1+p^{-2})^{-1}$. Jensen's formula bounds the number of zeros with multiplicity in $|s-s_h|<27/16$ by $O(A_h)$.
	
	In the coordinate $w=s-s_h$, remove those zeros $\alpha$ with the factors
	\[
	b_\alpha(w)=\frac{a_0(w-\alpha)}{a_0^2-\bar\alpha w},
	\qquad a_0=27/16 .
	\]
	The quotient is zero-free in the open disk. The factors have modulus one on its boundary and at most one at zero. Thus for the quotient $B$, the real part of $\log(B(w)/B(0))$ is bounded above by $O(A_h)$. Choose the logarithm zero at the centre. Borel--Carath\'eodory on an intermediate radius and Cauchy's derivative estimate bound its derivative by $O(A_h)$ for $|w|\le13/8$. The denominator of each factor contributes $O(1)$ there. This proves
	\[
	\frac{G_\chi'}{G_\chi}(s)=
	\sum_{|\rho-s_h|<27/16}\frac1{s-\rho}+O(A_h)
	\qquad (|s-s_h|\le13/8),
	\]
	where the zeros belong to $G_\chi$ and are repeated according to order.
	
	For $1/2<\sigma\le2$, take $|t-h|\le1/2$. This rectangle lies within the inner radius. All zeros in the sum satisfy $\Re\rho\le1/2$. At $2s$ the distances to the zeros are at least $1/2$, using the same estimate up to real part two and absolute convergence beyond it. For $\sigma>2$ use (1) directly. Together these observations give $|F_q(s)|\ll\phi\log(2q(2+|t|))/x$ for every $x>0$.
	\act{08}{Arie}{Where the square root comes from}
	For $n\ge2$ set $r_0=1-1/n$, $z=r_0\e^{\ii\theta}$, $D=|1+z|^2$. The Cauchy integral for $a_n$ has absolute bound
	\[
	|a_n|\le \frac{r_0^{-n}}{2\pi}\int_{-\pi}^\pi
	|F_q(s(z))|\,\frac{3r_0}{D}\dd\theta,\qquad
	x=\frac{3(1-r_0^2)}{2D}=\frac{1-r_0^2}{6}|s+1|^2 .
	\]
	The prefactor is bounded. The second identity gives more room near large heights.
	
	\sub{Near $-1$.}
	The arc $D\le12/n$ has angular length $O(n^{-1/2})$ since $D=(1-r_0)^2+4r_0\cos^2(\theta/2)$. Throughout the circle $|t|\le3n$. By the bound at the end of \S07 the integrand is $O(\phi n\log(2qn))$ because $Dx\gg1/n$. This arc costs $O(\phi\sqrt n\log(2qn))$.
	
	\sub{The rest of the circle.}
	Here $0<x\le1/4$, $|t|\le3/\sqrt D\le\sqrt n$ and the height is monotone. Indeed $t=-3r_0\sin\theta/D$ and the ratio of length to height variation is
	\[
	\frac{|\dd s|}{|\dd t|}
	=\frac{D}{(1+r_0^2)\cos\theta+2r_0}
	=\frac{D}{D-(1-r_0)^2(1-\cos\theta)}\le 3 .
	\]
	When $|t-h|\le1/2$ we have $x\ge(1+t^2)/(6n)\ge(1+h^2)/(12n)$. Each local pole at height $\gamma$ in the first log derivative therefore costs at most a constant times
	\[
	\int_{h-1/2}^{h+1/2}
	\frac{\dd t}{\sqrt{((1+h^2)/(12n))^2+(t-\gamma)^2}}
	\ll\log\left(2+\frac{n}{1+h^2}\right).
	\]
	The same estimate applies to the central term. There are $O(\phi A_h)$ poles with multiplicities in a block and the regular terms cost $O(\phi A_h)$ there. Crucially,
	\[
	\sum_{|h|\le2\sqrt n}\log\left(2+\frac n{1+h^2}\right)\ll\sqrt n .
	\]
	Separate $h=0$ and compare the decreasing positive summand with the integral of $\log(2+n/u^2)$ from zero to $2\sqrt n$. The substitution $u=v\sqrt n$ gives a finite constant times $\sqrt n$. This proves the claimed bound after restoring the cutoff. The case $n=1$ follows from (4). It also gives (5) since $\log(1+|C_{q,n}|)/n\to0$ at fixed $q$.
	
	\act{09}{Arie}{What a positive reading measures}
	\sub{The boundary case in Theorem 4.}
	Still supposing $d_q=1$, the residue $h_q>0$ at $s=1/2$ contributes $2h_q/(1-z^2)$ to $-s'F_q(s(z))$. The difference is regular near $z=1$. The cut error is regular there too. Thus
	\[
	\lim_{r\uparrow1}(1-r)\sum_{n\ge1} C_{q,n}r^{n-1}=h_q .
	\]
	The weights are positive with sum one and their mass on every finite prefix tends to zero. Consequently $\limsup C_{q,n}\ge h_q$. This supplies the lower bound for the positive-part root and finishes Theorem 4.\hfill$\square$
	
	\begin{minipage}[c]{.47\linewidth}
		\centering\plate{1}{54mm}{deviation}
		\legend{5}{Logarithmic radius at height three. Increasing the order amplifies a displacement.}
	\end{minipage}\hfill
	\begin{minipage}[c]{.49\linewidth}
		For a single location $\rho=\half+\delta+\ii\gamma$ let $U_n=\log|\lambda_\rho^n|$. Taking the difference and sum of the squared moduli gives
		\[
		\tanh(U_n/n)=\frac{3\delta}{\gamma^2+9/4+\delta^2}.
		\]
		The derivative of $U_n$ at $\delta=0$ is $3n/(\gamma^2+9/4)$. Fixed local sensitivity at large height requires order proportional to the square of the height.
	\end{minipage}
	
	\sub{A negative coefficient by rational arithmetic.}
	At $q=1$ and $n=2$ formula (4) gives
	\[
	C_{1,2}=3+\sum_{p\le1024}3(\log p)(2-3\log p)/p^2 .
	\]
	Every summand is negative. For each prime put $k=\lfloor\log_2p\rfloor$,
	$A(u)=2u+2u^3/3$ and $\ell_p=kA(1/3)+A((p-2^k)/(p+2^k))$. The series for $2\operatorname{arctanh} u$ gives $2/3<\ell_p<\log p$. Since $v(2-3v)$ decreases for $v>1/3$, both the cut and uncut coefficients are below
	\[
	3+\sum_{p\le53}3\ell_p(2-3\ell_p)/p^2<-1/50 .
	\]
	The last comparison uses only the sixteen primes from $2$ through $53$. An exponential growth test tolerates negative individual readings.
	
	\act{10}{Coda}{A single criterion and two ways to use it}
	\sub{Corollary 5.}
	Take any positive integers $L_j\to\infty$ and $b_j\to\infty$. The following three statements are equivalent.
	\begin{enumerate}
		\item Every zero in the open critical strip of every Dirichlet $L$-function lies on the critical line.
		\item For every $a_0\ge3$ there exists an integer $a\ge a_0$ for which (2) admits a one-sided affine bound on the entire tail.
		\item For each $q\ge1$ one has
		\[
		\liminf_{j\to\infty}\ \max_{1\le k\le b_j}
		\frac{\log(1+\pplus{C_{q,kL_j}})}{kL_j}=0.
		\]
	\end{enumerate}
	\emph{Proof.} Corollary 3 gives the first equivalence. For the second, the proof of (5) applies with $L=L_j$ because eventually $b_j\ge2M$ whenever $d_q<1$. Reflection across the critical line for the family of characters supplies the left half of the strip.\hfill$\square$
	
	For example take $L_j=2^j$ and $b_j=\lceil\log(2+j)\rceil$. At a single $q$, (4) examines the whole right half-plane. At a single $a$, (2) examines only a tangent disk. Their equivalence in the corollary uses the quantifier over stages. The two prime sums cannot be substituted row by row.
	
	\sub{From a criterion to an estimate.}
	The exponentially small cutoff error alone cannot bound the retained sum. We next use a positive interval comparison to control the signed discrepancy. This takes the second statement of Corollary 5 as the target and leaves the Laguerre calculation as a different way of reading the same zero condition.
	
	\partx{III. Recitative. From the interval inequality to all orders}{3}
	\act{11}{Recitative}{The external arithmetic input}
	Fix $Q\ge1$, $d=\varphi(Q)$, a reduced class $l$ and $0<h\le1/10$.
	Write $\Lambda$ for the von Mangoldt function. Put
	\[
	H(t)=(e^{-|t|/2}-e^{-h}e^{|t|/2})_+,\qquad
	A=\int_{\RR}H(t)e^{-t/2}\dd t=h(1-e^{-h}).
	\]
	The following inequality is the only nonclassical arithmetic input through \S17. Take $L=\mathbb Q(\zeta_Q)$, with $\zeta_Q$ a primitive $Q$th root of unity, and $K\ge1$ covering all primes dividing $Q$. For $y>h$ assume
	\begin{equation}
		\sum_{\substack{p>K,\ k\ge1\\p^k\equiv l\bmod Q}}
		\frac{\log p}{p^{k/2}}H(y-k\log p)
		\ \le\ \frac{A}{d}(e^{y/2}+2+e^{-y/2})+2C_L(h).
		\tag{7}
	\end{equation}
	Here $C_L(h)$ is independent of $l,y$. This is the two-interval case of Theorem 2.1 of \cite{liu} specialized as in its \S3. Its arithmetic proof in \S\S5--7 there uses the spectral height estimates of \cite{height}.
	
	\sub{Checking the specialization.}
	Use intervals $[0,h)$ and $[y,y+h)$ with labels $1,l$ and heights $1,e^{y/2}$. Even when $l=1$ the intervals are disjoint. The diagonal price is $(1+e^ye^{-y})C_L(h)$. The product of the ordinary and exponentially weighted integrals is $A(1+e^{y/2})(1+e^{-y/2})$. Arithmetic Frobenius acts by the $p$th power. Since $t=k\log p>h$, only one cross term survives. Its overlap integral is
	\[
	e^{y/2}\int_{[t,t+h)\cap[y,y+h)}e^{-v}\dd v
	=e^{-t/2}H(y-t).
	\]
	This accounts for both the prime weight and the orientation of the class.
	
	\sub{The signed window theorem.}
	On the whole line $\RR$ define
	\[
	\mu_l=\sum_{\substack{p^k\equiv l\bmod Q\\k\ge1}}(\log p)p^{-k/2}\delta_{k\log p}
	-d^{-1}e^{t/2}\dd t,\qquad \Phi_l=H*\mu_l .
	\]
	The density extends over all $t\in\RR$, so its convolution contributes $-Ae^{y/2}/d$ even at $y=0$. Restoring the finitely many omitted bases costs $O(1)$ by geometric summation. Thus $\Phi_l\le C$ on $\RR$ by (7) and boundedness on the left. We will prove for $V\in C_c^2(0,\infty)$ supported in a fixed compact interval $I\subset(0,\infty)$ and $X>0$ that
	\[
	E_l(X,V):=\sum_{n\equiv l\bmod Q}\Lambda(n)V(n/X)-\frac Xd\int V,\quad |E_l(X,V)|\le C_{Q,h,I}\sqrt X\|V\|_{C^2}.
	\]
	\act{12}{Recitative}{From one sign to two signs}
	We sum over the classes before localizing in $y$. Compare \cite[Lemma 3.1]{liu} for the convergence step. Write
	$\Phi=\sum_l \Phi_l$ and $W(z)=\int H(v)e^{-zv}\dd v$. For $\re z>1/2$
	the half-line Laplace transform is
	\[
	\mathcal L \Phi(z)=W(z)
	\left(-\frac{\zeta'}{\zeta}(\tfrac12+z)
	-\sum_{p\mid Q}\frac{\log p}{p^{1/2+z}-1}\right)
	-\frac{A}{z-1/2}.
	\]
	Every atomic translate lies above zero since $h<\log 2$. We restrict to $y\ge0$ only \emph{after} convolving the full density. Its transform is therefore exactly $-A/(z-1/2)$. The pole at $1/2$ cancels since $W(1/2)=A$. There are no real
	zeta zeros in $(0,1)$, by the alternating series. Hence this expression
	is regular near the whole nonnegative real ray, including zero.
	No information about zeros at large imaginary height is used.
	
	\hd{Convergence of the positive remainder}
	Choose $C>0$ with $\Phi_l(y)\le C$ for $y\ge0$.
	The function $P=dC-\Phi$ is nonnegative. Its Laplace transform
	is regular at every positive real argument by continuation.
	Landau's argument gives convergence for every real $s>0$. Indeed at
	a positive finite convergence abscissa, Taylor expansion in $s_0-s$
	from a point just to its right has integrated nonnegative coefficients.
	Regularity through the abscissa would give convergence to the left
	by monotone convergence. This contradiction proves the assertion.
	In particular $e^{-sy}\Phi$ is absolutely integrable for every $s>0$.
	
	\hd{From convergence to a uniform local bound}
	For fixed $W_0>0$ take $K(u)=(\sin(\delta u)/(\delta u))^4$.
	Choose $\delta$ so small that $K$ is bounded below by a positive constant
	on $[-W_0,W_0]$ and $[-4\delta,4\delta]$ lies in the frequency neighbourhood
	of regularity at zero. Fourier inversion, with angular frequency, gives
	\[
	\left|\int_0^\infty e^{-sy}K(y-x)\Phi(y)\dd y\right|=O(1)
	\]
	uniformly in $x$ and small positive $s$. Indeed $\widehat K$ is integrable
	and supported in that interval, where $\mathcal L \Phi(s+i\xi)$ is bounded.
	For $x\ge0$ the same integral with $dC$ costs $O(1)$ by integrability of $K$. Apply Fatou to $P$. Since
	$|\Phi_l|\le C+P$ on the half-line, we obtain
	\[
	\int_{x-W_0}^{x+W_0}|\Phi_l(y)|\dd y\ll_{Q,H,W_0}1 \quad(x\in\RR).
	\tag{8}
	\]
	
	\act{13}{Recitative}{Two boundary modes and a lattice Green function}
	Set $\mathcal D=1/4-\partial_t^2$, $u=e^{-h/2}$ and
	$\mathcal P_h=(1+u^2)I-u(T_h+T_{-h})$, with $T_h f(y)=f(y+h)$.
	The derivative jumps of $H$ at $-h,0,h$ are $u,-(1+u^2),u$.
	Consequently
	\[
	\mathcal D H=(1+u^2)\delta_0-u(\delta_h+\delta_{-h}),\qquad
	\mathcal G_h=\frac1{1-u^2}\sum_{k\in\mathbb Z}u^{|k|}T_{kh}.
	\]
	The three coefficients telescope to give $\mathcal P_h\mathcal G_h=I$ on bounded functions. The inverse series preserves
	the bound $O(1)$ because its first absolute moment is finite.
	
	\hd{Moving the derivatives to the test}
	For $g(t)=e^{t/2}V(e^t)$, $\check g(t)=g(-t)$ write
	$U(y)=(\mu_l*\check g)(y)=e^{-y/2}E_l(e^y,V)$.
	We have
	$\mathcal P_h U=\Phi_l*\check{\mathcal Dg}$, with the check denoting reflection.
	Integration by parts on compact supports justifies this identity, first for smooth tests and then by approximation in $C^2$. By (8) the right side is bounded by $C\|V\|_{C^2}$ uniformly in $y$.
	Applying the Green operator gives a particular
	solution with the same bound.
	
	\hd{Why the solution is unique}
	On each orbit $y+h\mathbb Z$ a homogeneous solution is
	$A_y e^{kh/2}+B_y e^{-kh/2}$ at $y+kh$. The fixed-modulus prime
	number theorem gives $U(y)=o(e^{y/2})$ at $+\infty$ for each fixed test.
	At $-\infty$ one has $U(y)=-e^{y/2}\int V/d$ eventually.
	The difference from the particular solution is therefore bounded at
	$-\infty$ and $o(e^{y/2})$ at $+\infty$, killing both modes.

	Thus $U$ is the particular solution. Its norm bound is uniform even though
	the qualitative prime number theorem was used separately for each test.
	Multiplication by $\sqrt X$ proves the window theorem. A direct unqualified
	convolution of the infinite Green series with the original prime measure
	would have been unjustified at its exponential growth rate.\hfill$\square$
	
	\sub{Equivalent form.}
	Taking $V(x)=x^{-1/2}g(\log x)$, the result gives, uniformly in $y\in\RR$,
	\[
	\left|\int g(t-y)\dd\mu_l(t)\right|\ll_{Q,h,I'}\|g\|_{C^2}
	\quad\text{if }\operatorname{supp}g\subset I'
	\]
	for each fixed compact interval $I'$. Here $X=e^y$. We will sum these estimates over translates of the same interval.\hfill$\square$
	
	\act{14}{Recitative}{The original rows, including the cutoff}
	Take $Q=q=a!$, $l=1$ and $c,R,r,\phi$ as in \S02. Let $S_{a,0}=0$ and $d_j=S_{a,j+1}-S_{a,j}$. On $\RR$ put
	\[
	g_j(u)=\ind_{\{u\ge0\}}e^{-u}u^j/j!\,,\qquad f_j(t)=g_j(Rt).
	\]
	For $j\ge4$ these functions have three continuous derivatives. Since $R-1/2=a$,
	\[
	\int_0^\infty e^{t/2}f_j(t)\dd t=R^j/a^{j+1}=r^j/a.
	\]
	At $t=k\log p$ the weight $p^{-k/2}f_j(t)$ is $p^{-kc}(Rk\log p)^j/j!$. Thus the following is an exact identity, with $E_a$ from (3).
	\begin{equation}
		d_j=-\phi\int_{\RR} f_j\dd\mu_1+
		\phi\!\!\!\sum_{\substack{k\ge2,\ p^k\equiv1\bmod q}}
		\frac{\log p}{p^{k/2}} f_j(k\log p)+[z^j]E_a .\tag{9}
	\end{equation}
	
	\sub{Summing the local estimates.}
	Take translates $\eta(t-m)$, $m\in\Z$, of a smooth partition of unity supported in $[-1,1]$ before translation. For instance divide a bump positive on $(-1,1)$ by the sum of its translates. Apply \S13 on this fixed interval to $u\mapsto\eta(u)f_j(u+m)$.
	For every $C^1$ function on a length-two interval its supremum is bounded by the integral of its absolute value plus that of its derivative. Finite overlap and the product rule give
	\[
	\sum_m\|\eta(\cdot)f_j(\cdot+m)\|_{C^2}
	\ll \sum_{\nu=0}^3\|f_j^{(\nu)}\|_1\le\sum_{\nu=0}^3 2^\nu R^{\nu-1}.
	\]
	Indeed $\|g_i\|_1=1$ and $g_i'=g_{i-1}-g_i$ on $(0,\infty)$. This justifies summation with a constant independent of $j$. For each fixed row the defining integral also converges absolutely by exponential decay.
	
	\sub{Removing prime powers.}
	For squares the total weight $(\log p)/p$ on $m\le2\log p<m+1$ is $O(1)$ by Chebyshev's bound. Summing the local suprema of $f_j$ costs $O_a(1)$ by the same argument. The mass for $k\ge3$ is summable. The last term of (9) is exponentially small by \S02. Absorb the first four finite rows into the constant. We have proved
	\[
	\boxed{\quad |d_j|\le C_a\ (j\ge0),\qquad |S_{a,N}|\le C_a N.\quad}\tag{Aff}\label{eq:affine}
	\]
	This proves the affine bound in Theorem 2(i) at the chosen stage. The constant may depend on $a$.
	
	\act{15}{Recitative}{Completion of the deduction}
	\sub{A zero cannot stay outside every disk.}
	Let $\chi$ be any Dirichlet character of conductor $f$. Suppose $L(s,\chi)$ has a zero $\rho=1/2+u+\ii\gamma$ with $0<u<1/2$. Choose a single integer $a\ge3$ so large that
	\[
	f\mid a!,\qquad 2(a+1/2)u>u^2+\gamma^2 .
	\]
	The primitive character inducing $\chi$ has the same zero, since an omitted factor $1-\chi^*(p)p^{-s}$ is nonzero for $\Re s>0$. Induction to modulus $a!$ retains this zero. The inequality puts it strictly inside $|c-s|<R$. But \eqref{eq:affine} at this fixed stage and Theorem 2 exclude every such zero. Applying the functional equation to the primitive character and its conjugate excludes $0<\Re\rho<1/2$ as well \cite{dav}. The principal case includes the Riemann zeta function.
	
	\sub{The constant term.}
	Now the circle $|s-c|=R$ meets the line of zeros only at $s=1/2$. In particular noncentral boundary poles allowed by the fixed-stage criterion disappear. Put
	\[
	D(z)=F_q(c-Rz)+E_a(z)=\sum_{j\ge0}d_jz^j,\quad
	\lambda_a=h_q/R,\qquad B(z)=D(z)-\frac{\lambda_a}{1-z}.
	\]
	The derivative identity in Lemma 1 gives residue $h_q$ at $s=1/2$. By meromorphic continuation and compactness $B$ is holomorphic on $|z|<1+\epsilon_a$ for some $\epsilon_a>0$. Consequently for a $\theta_a<1$,
	\[
	d_j=\lambda_a+O_a(\theta_a^j),\qquad
	S_{a,N}=\lambda_a N+B(1)+O_a(\theta_a^N).
	\]
	In particular $B_a=B(1)$ is the constant Laurent coefficient of $F_q$ at $1/2$ plus $E_a(1)$. This proves the main theorem.\hfill$\square$
	
	\sub{A direct check of the logical direction.}
	The translated estimate in \S13 also gives a holomorphic transform $\int_{[0,\infty)}e^{-zt}\dd\mu_1(t)$ for $\Re z>0$, interpreted by a smooth unit partition. The pieces on a compact subset of that half-plane are bounded by $C e^{-\epsilon m}$ away from the finite initial interval. On $\Re z>1/2$ the transform equals
	\[
	-\frac1d\sum_{\chi\bmod Q}\frac{L'}{L}(1/2+z,\chi)-\frac1{d(z-1/2)} .
	\]
	The pole at $z=1/2$ cancels. All zero residues have the same negative sign. This recovers the conclusion at any fixed $Q$ without passing through factorials. It checks the signs in the longer proof.
	
	\partx{IV. A single weighting of the residue classes}{4}
	\act{16}{One weight}{Separating coincident zeros}
	Fix $Q,h$ as in \S11. Choose an irrational $0<\alpha<1$, for example $1/\sqrt2$. Form
	\[
	J(y)=\sum_{l\in(\Z/Q\Z)^\times}\Phi_l(y)-\alpha \Phi_1(y).
	\]
	The class $1$ retains the positive weight $1-\alpha$. The other weights are one. In particular (7) bounds $J$ from above. For primes coprime to $Q$, the class $1$ describes complete splitting. The same irrational discount and separation of multiplicities occur in parallel work \cite[Theorem 12.3, pp.~43--45]{liuparallel}. That test compares two smoothed scales with the first at a fourth power. Our test uses a single compact window sampled at squares in \S17.
	
	\sub{Proposition 6.}
	Even without (7), the single hypothesis $J(y)\le C_\epsilon e^{\epsilon y}$ for every $\epsilon>0$ and $y\ge0$ implies the critical-line assertion for the family modulo $Q$.
	
	\emph{Proof.}
	For $s=1/2+z$ the transform of $J$ continues meromorphically to $\Re z>0$ as
	\[
	W(z)\left[-\frac{\zeta'}{\zeta}(s)-\sum_{p\mid Q}\frac{\log p}{p^s-1}
	+\frac{\alpha}{d}\sum_{\chi\bmod Q}\frac{L'}{L}(s,\chi)\right]
	-\frac{(1-\alpha/d)A}{z-1/2}.
	\]
	The endpoint calculation is the same as in \S12. Direct integration gives
	\[
	W(z)=\prod_{\pm}\frac{1-e^{-(1/2\pm z)h}}{1/2\pm z}.
	\]
	It has no zeros in $0<\Re z<1/2$ and is positive on the real axis. The apparent pole at $1/2$ cancels. At a family zero $\rho$ to the right of the line the residue is
	\[
	W(\rho-1/2)\left[\frac{\alpha}{d}m_Q(\rho)-m_\zeta(\rho)\right]\ne0 .
	\]
	Here $m_\zeta$ is the order for $\zeta$ alone. The bracket cannot vanish by irrationality. At a real zero it is strictly positive by the alternating series for $\zeta$.
	
	Fix $0<\epsilon<1/2$. The transform of the nonnegative function $C_\epsilon e^{\epsilon y}-J(y)$ converges far to the right. If its abscissa were $>\epsilon$, the Taylor argument of \S12 would force a real singularity there. The only possible such pole is simple with \emph{negative} residue. Approaching it from the right would give a negative transform. Thus the transform converges on $\Re z>\epsilon$ and $\mathcal LJ$ is holomorphic there. Let $\epsilon$ decrease to zero. The nonzero residues exclude every right-hand zero. Reflection concludes the proof.\hfill$\square$
	
	\act{17}{One weight}{Sampling only at the squares}
	Write $J_{\rm p}$ for the same score with prime powers of exponent at least two omitted, retaining the centering term. Since $H$ is bounded with fixed compact support, the square and higher-power estimates of \S14 give $J-J_{\rm p}=O_{Q,h}(1)$ for $y\ge0$.
	
	\sub{A finite test.}
	Take $h=\log(11/10)$ and $n\ge1$. Define
	\[
	w_n(p)=
	\begin{cases}
		1/n-10n/(11p),& 10n^2/11\le p\le n^2,\\
		n/p-10/(11n),& n^2<p\le11n^2/10,\\
		0,&\text{otherwise}.
	\end{cases}
	\]
	Each weight is nonnegative. Substitution in $p^{-1/2}H(2\log n-\log p)$ gives exactly $w_n(p)$. Hence the sampled score is
	\[
	J_n=\sum_{p\nmid Q}(1-\alpha\ind_{\{p\equiv1\bmod Q\}})(\log p)w_n(p)
	-(1-\alpha/d)\frac{n}{11}\log(11/10).
	\]
	
	\sub{Corollary 7.}
	A uniform upper bound for $J_n$ implies the assertion of Proposition 6. The external interval comparison supplies such a bound. In fact for the implication alone one may allow $J_n\ll_\epsilon n^\epsilon$ from above for each $\epsilon>0$.
	
	\emph{Proof.}
	Given $2\log n\le y<2\log(n+1)$, the distance to the lower endpoint is at most $2/n$. The union of the two log windows is contained in $[\log(c_1 n^2),\log(c_2 n^2)]$ with positive absolute $c_1,c_2$. Chebyshev's estimate gives total weight $\sum(\log p)/\sqrt p=O(n)$ on this union. The Lipschitz bound for $H$ therefore costs $O(1)$. The centering term changes by $O(1)$ too. Thus
	\[
	J(y)=J_n+O_{Q,h}(1).
	\]
	Use Proposition 6 for the implication and (7) for the asserted bound.\hfill$\square$
	
	\sub{Why irrationality matters.}
	The sign argument excludes real poles. To see the complex poles one also needs the residue to survive shared zeros. Irrationality is an exact algebraic way to prevent equality of two multiplicity ratios. It supplies no uniform lower bound for near cancellation as the multiplicities grow.
	\partx{V. Jordan traces and polarisation}{5}
	\act{18}{Polarisation}{A marked trace and a positive energy}
	A signed prefix can be small when the nearest poles have cancelling phases. The positive energy below recovers their radius from a block of prefixes. The bounded Cayley trace in \S19 counts distinct interior poles without tracking their phases.
	
	Fix $a$, abbreviate $S_j=S_{a,j}$ and let $J_ne_i=e_{i+1}$ for $0\le i<n-1$, $J_ne_{n-1}=0$. In the truncated polynomial algebra put
	\[
	T_n=J_n(I-J_n)^{-1}D(J_n)=\sum_{r=1}^{n-1}S_rJ_n^r,\quad G=I+T_n,\quad Y=GG^t.
	\]
	Only the coefficients of $D$ are needed. The ordinary trace of $G$ is $n$. In contrast the marked trace $\tr(e_0e_N^tG)=S_N$ for $0<N<n$. Since the first row of $G$ is $e_0^t$, the Hadamard rotation $h_\pm=(e_0\pm e_N)/\sqrt2$ gives
	\[
	h_+^tYh_+-h_-^tYh_-=2S_N.
	\]
	The symplectic matrix $\operatorname{diag}(G,G^{-t})$ maps $\ii I$ to $\ii Y$ by the action $Z\mapsto(AZ+B)(CZ+D)^{-1}$ of a block matrix with rows $(A,B),(C,D)$.
	
	\sub{Theorem 8.}
	Let $\delta_a$ be the least modulus of an interior pole of $D$, or one if there is none. For the energy $\mathcal E_n=\tr Y$ we have
	\[
	\mathcal E_n=n+\sum_{r=1}^{n-1}(n-r)S_r^2,\quad
	\mathcal E_{n+1}-2\mathcal E_n+\mathcal E_{n-1}=S_n^2,\quad
	\lim_{n\to\infty}\mathcal E_n^{1/(2n)}=\delta_a^{-1}.
	\]
	\emph{Proof.}
	Disjoint subdiagonals give the first identity. Subtraction gives the second with $\mathcal E_0=0$. If $\delta_a=1$, Theorem 2 gives
	$\mathcal E_n=n+\lambda_a^2 n^2(n^2-1)/12+O_a(n^3)$.
	Otherwise let $\xi$ run over the $k$ distinct nearest poles. Taking principal parts in (3) gives
	\[
	S_n=\sum_{|\xi|=\delta_a}\frac{m_q(c-R\xi)}{R(1-\xi)}\xi^{-n}
	+o_a(\delta_a^{-n}) .
	\]
	The vector $(S_{n-j})_{1\le j\le k}$ is the fixed invertible matrix $(\xi^j)_{j,\xi}$ applied to these leading summands, up to $o_a(\delta_a^{-n})$. Its norm is at least a positive multiple of $\delta_a^{-n}$ eventually. The matching upper bound for $\mathcal E_n$ follows from $\sum_{j\ge1}j\delta_a^{2j}<\infty$.\hfill$\square$
	
	One size loses the sign under $T_n\mapsto-T_n$. A sequence of sizes still determines exponential growth. The constants for near-colliding poles in this argument depend on $a$.
	
	\act{19}{Polarisation}{A bounded trace that counts interior poles}
	Set $m\ge1$, $\ell=1+\lfloor\log_2 m\rfloor$ and $n=m+2\ell-1$. Select a block of $D(J_n)$ in reversed column order,
	\[
	H_{ij}=D(J_n)_{m+\ell-1+i,\,\ell-1-j}=d_{m+i+j},\qquad 0\le i,j<\ell .
	\]
	Write $A=H/\ell^2$. The lower symplectic shear with block rows $(I,0),(A,I)$ sends $\ii I$ to
	\[
	Z=\ii(I+\ii A)^{-1}=X+\ii Y,\quad Y=(I+A^2)^{-1},\quad X=AY .
	\]
	The real symmetric matrix $A$ has Cayley transform $C=(I+\ii A)(I-\ii A)^{-1}=2\ii\overline Z-I$. Put
	\[
	\mathcal D_m=\frac{\ell-\Re\tr C}{2}
	=\tr(I-Y)=\sum_{j=1}^{\ell}\frac{\sigma_j(A)^2}{1+\sigma_j(A)^2}
	\]
	where $\sigma_j$ are the decreasing singular values.
	
	\sub{Theorem 9.}
	At a fixed stage, $\lim_m\mathcal D_m$ equals the number of distinct poles of $D$ inside the disk.
	
	\emph{Proof.}
	Subtract all $k$ interior principal parts. The remainder has bounded coefficients by the simple boundary poles and continuation past the circle. The pole block before scaling is
	\[
	V\operatorname{diag}\left(\frac{m_q(c-R\xi)}{R\xi}\xi^{-m}\right)V^t,
	\qquad V_{i,\xi}=\xi^{-i}.
	\]
	For $\ell\ge k$ its first $k$ rows and columns form a square block whose least singular value grows at least as $c_a(\max|\xi|)^{-m}$ if $k>0$. This follows by the two fixed Vandermonde factors and is unaffected by equal moduli. Compression cannot increase any singular value. The full pole block has rank $k$. After division by $\ell^2$ the error has Frobenius norm $O_a(1/\ell)$. Thus the leading $k$ summands tend to one. The remaining squared singular values sum to at most the squared error norm by best rank-$k$ approximation. The proof includes $k=0$.\hfill$\square$
	
	From \eqref{eq:affine} in its row form one gets $\mathcal D_m\le\|A\|_F^2\ll_a\ell^{-2}$. This is a geometric reading of the arithmetic bound. The cost of the comparison still enters through the rows.
	
	\act{20}{Polarisation}{Which Weyl measurements retain the sign?}
	For $Z=X+\ii Y$ from \S19 let $\psi_Z(x)$ be the unit normalization of $\exp(\ii x^tZx/2)$ on $\RR^\ell$. Define
	\[
	\chi_Z(u,v)=\int\overline{\psi_Z(x+u/2)}e^{\ii v^tx}\psi_Z(x-u/2)\dd x .
	\]
	The phase difference in the integrand is $(v-Xu)^tx$. Completing the Gaussian square gives
	\[
	-4\log\chi_Z(u,v)=u^tYu+(v-Xu)^tY^{-1}(v-Xu)
	=\|u-Av\|^2+\|v\|^2 .
	\]
	Translations alone give $\chi_Z(e_i,0)=e^{-1/4}$ for every $A$. For the two oriented probes $h_\pm=(e_i,\pm e_j)/\sqrt2$,
	\[
	2\log\frac{\chi_Z(h_+)}{\chi_Z(h_-)}=A_{ji}.
	\]
	This is an exact identity. Taking a logarithm is poorly conditioned for absolute errors near zero.
	
	\sub{Finite Weyl coordinates.}
	Let $Se_j=e_{j+1\bmod\ell}$, $Me_j=\omega^je_j$, $\omega=e^{2\pi\ii/\ell}$. Then $W_{uv}=S^uM^v$ are orthonormal for $\ell^{-1}\tr(B^*C)$ by summing roots of unity. Write $C=\sum c_{uv}W_{uv}$. The relation $MS=\omega SM$ gives
	\[
	\mathcal D_m=\tfrac{\ell}{2}(1-\Re c_{00}),\qquad
	\ell^{-1}\tr C^2=\sum_{u,v}c_{uv}c_{-u,-v}\omega^{-uv}.
	\]
	Dropping the phase in the second expression can change the measurement.
	
	\sub{A reproducible example at $11!$.}
	For $m=108$, $\ell=7$, the integer cutoff in \S02 gives $X_{108}=44\,606\,363$. Trial division of $1+kq$ through $X_{120}$ leaves $39\,916\,801$ and $199\,584\,001$. The first enters in row $108$. With the scale $49$ we obtain
	\[
	S_{109}=252.26811998\ldots,\quad
	\mathcal D_{108}=0.81440680\ldots,\quad
	(\ell-\Re\tr C^2)/2=0.60459345\ldots .
	\]
	To enclose $\log p$ write $p=2^k u$, $1\le u<2$, and use $2\operatorname{arctanh}((u-1)/(u+1))$ for $\log u$ and the same series at $1/3$ for $\log2$. After 68 terms the tail is at most $2(1/3)^{137}/(137(1-1/9))$. Rational interval evaluation of (2) then suffices. For a section perturbation $\epsilon$ in operator norm the inverse identity for $I+\ii A$ bounds the error of $(\ell-\Re\tr C^j)/2$ by $j\ell\epsilon$.
	\partx{VI. Uniformity and the boundary conditions}{6}
	\act{21}{Uniformity}{Which constants can be common?}
	Use $q=a!$, $a\ge3$, $\phi=\varphi(q)$, $T=\log q$, $t=N/R$ and $\kappa=\#\{\chi\bmod q:\chi^2=1\}$. Three different questions are involved.
	
	\sub{An obstruction before any arithmetic comparison.}
	There is no fixed $K$ with $S_{a,N}\le C_a+KN$ for $N\ge N_0(a)$ on an unbounded set of stages. Indeed Theorem 2 would give
	\[
	K\ge h_q/R\ge \kappa/(2R)=2^{\pi(a)}/R\qquad (a\ge4).
	\]
	Here $\pi(a)$ counts primes up to $a$. The $2$-primary component gives four characters of order dividing two and every odd prime-power component gives two. The right side diverges by the prime number theorem. The divergence comes from removing the squares, even without any central zero of a primitive factor.
	
	There is also a finite obstruction. For $b=R/\beta$ take $j=\lfloor aT/(4\log b)\rfloor$. For large $a$, $\log(\phi(j+1)/\beta^2)+j\log b<\beta\log(q-1)$. Thus $X_i<q+1$ for $i\le j$ and $S_{a,j+1}=2(r^{j+1}-1)$, with $\log r^{j+1}\sim T/(8\log2)$. No cancellation argument can remove the initial empty interval.
	
	\sub{Uniform estimates.}
	We prove the following two results from arithmetic comparisons.
	\begin{itemize}
		\item Assuming the multi-label comparison in \S22, we can control the signed errors in all reduced classes at once. For fixed $h,I$,
		\[
		\left(\sum_l |E_l(X,V)|^2\right)^{1/2}
		\ll_{h,I}\sqrt X\log(2Q)\|V\|_{C^2}. \tag{10}
		\]
		Sections 22--23 prove (10) directly, using \S12 only for $Q=1$.
		\item Using (7) and the deduction in \S15, we obtain the following estimate with absolute implied constants, simultaneously for $a\ge3,N\ge1$:
		\[
		S_{a,N}\le\left(\tfrac{\phi}{2}+O(\phi/T)+\tfrac{\kappa}{2}\right)t
		+O\big(\phi T\log(2T)\big). \tag{11}
		\]
		In particular $\sup_{N\ge1}(S_{a,N})_+/(\phi N)\ll\log(2a)/a$.
	\end{itemize}
	The sharper estimate (11) is downstream of the zero theorem. We do not use it to initiate the proof of that theorem.
	
	\act{22}{Uniformity}{Recovering signs from positive inputs}
	Let $G=(\Z/Q\Z)^\times$ have size $d$. Take $K=\max(\{1\}\cup\{p:p\mid Q\})$ and let $\Phi_l^K$ omit bases $p\le K$ while retaining the centering term in \S11. Write $T_K=\sum_l \Phi_l^K$. For $y>h$ place initial and final heights $x_\tau,e^{y/2}z_\tau$ at $0,y$ on sheet $\tau\in G$, with $x,z$ nonnegative real vectors. Put $B=\sum x_\tau$, $D=\sum z_\tau$. For (10) assume the following comparison for all such $x,z$. It is the multi-label specialization of \cite[Theorem 2.1]{liu} by the overlap calculation of \S11.
	\[
	\sum_l \Phi_l^K(y)\sum_\tau x_\tau z_{l\tau}
	\le C_L(h)(\|x\|_2^2+\|z\|_2^2)
	+\frac A d (B^2+D^2+e^{-y/2}BD).
	\]
	The term $e^{y/2}BD$ cancels against the centering. With $D_L=d^{-1}\log|\operatorname{disc}L|\le\log Q$ by \cite{wash}, the diagonal in \cite[Theorem 2.1]{liu} is
	\[
	C_L(h)=\frac{1-e^{-h}}{2}\left(D_L-\gamma_E-\log(2\pi)-\log(1-e^{-h})+\frac{h}{e^h-1}\right)
	\ll_h\log(2Q).
	\]
	
	\sub{A real cut.}
	For a desired label $l_0$, take a uniformly random subset $U$ of $G$, $x=\ind_U$ and $z=\ind_{G\setminus l_0 U}$. The expected inner sum is zero for $l=l_0$ and $d/4$ otherwise. Division by $d/4$ gives
	\[
	T_K-\Phi_{l_0}^K\le4C_L(h)+A\left[2(1+1/d)+(1-1/d)e^{-y/2}\right].
	\]
	The omitted component is now bounded from below once the total is known.
	
	\sub{All Fourier directions.}
	For a nonprincipal character $\chi$, let $\omega$ be uniform on $\{1,-1,\ii,-\ii\}$. Take
	\[
	x_\tau=1+\Re(\omega\chi(\tau)),\qquad
	z_\tau=1+\Re(\omega e^{\ii\theta}\chi(\tau)).
	\]
	Both totals equal $d$. The expected sum of squared norms is $3d$. Averaging and dividing by $d$ gives
	\[
	T_K+\tfrac12\Re\left(e^{\ii\theta}\sum_l\chi(l)\Phi_l^K\right)
	\le 3 C_L(h)+A(2+e^{-y/2}).
	\]
	Since $\mathbb E\omega^2=0$ this includes real characters. Maximizing over $\theta$ gives the modulus of the Fourier coefficient. A lower bound on $T_K$ is still needed.
	
	\act{23}{Uniformity}{From a family norm to the marked row}
	Let $\Phi_*$ denote the convolution for $Q=1$ with every prime base. For $y>\log Q+h$ the removed first powers cannot occur. All removed powers of exponent at least two together cost $O_h(1)$ as in \S14. Their class vector has Euclidean norm bounded by its total mass. Hence $T_K=\Phi_*+O_h(1)$. Parseval with normalization $d^{-1}\sum_\chi$ on the Fourier side gives
	\[
	\|(\Phi_l(y))_l\|_2\ll_h\log(2Q)+|\Phi_*(y)|.
	\]
	For $y\le\log Q+h$ the active interval of integers has length at most $(e^{2h}-1)Q<Q$. All represented residues are distinct. The squared atomic norm is bounded by a constant times $\sum_{e^{y-h}\le n\le e^{y+h}}(\log n)^2/n\ll_h\log^2(2Q)$.
	The centering has norm $Ae^{y/2}/\sqrt d\ll_h\sqrt{\log(2Q)}$ since
	\[
	Q/d=\prod_{p\mid Q}(1+1/p)(1-1/p^2)^{-1}
	\le\zeta(2)\sum_{j\le Q}1/j .
	\]
	This covers negative $y$ as well. Apply (8) only to $\Phi_*$. Minkowski's inequality in \S13 followed by the absolutely summable Green inverse proves (10). The boundary argument there is componentwise at fixed $Q$ and introduces no quantitative dependence on the prime number theorem.
	
	\sub{A direct all-orders consequence.}
	The translated form of (10) controls $\mu_1$ with cost $O(\log(2q))$. To make the scaling in \S14 explicit, note that $\|g_j'\|_1=2\max g_j\ll j^{-1/2}$ by unimodality and Stirling's formula. For $j\ge6$ write $g_j$ as the convolution of three gamma densities with integer shapes summing to $j+1$ and differing by at most one. Differentiate distinct factors to get $\|g_j^{(\nu)}\|_1\ll j^{-\nu/2}$ for $0\le\nu\le3$. Hence for $j\ge R^2$ the test cost is
	\[
	\sum_{\nu=0}^3 R^{\nu-1}\|g_j^{(\nu)}\|_1\ll 1/R .
	\]
	The powers in (9) cost $O(\phi/R)$ by the same estimate, its cutoff costs $O(\phi^{1/6})$ by \S02 and for $j<R^2$ one has $d_j\le r^j/a\ll\phi/R$ by factorial growth. Thus
	\[
	(d_j)_+\ll \phi\log(2q)/R\quad\text{for every }a,j .
	\]
	This one-sided estimate uses the multi-label comparison but no zero-location assertion. We next sharpen it for prefixes after \S15.
	
	\act{24}{Boundary data}{The two endpoints and the trivial zeros}
	On writing $s=1/2+z$, the symbol of the difference operator $\mathcal P_h$ is
	\[
	(1-e^{h(s-1)})(1-e^{-hs})=s(1-s)W(s-1/2).
	\]
	The endpoints are $s=0,1$ together with their translates by $2\pi\ii/h$. At the real endpoints the factors $s(1-s)$ cancel in the transform of $H$, where $W(\pm1/2)=A$. On the real line the two free modes are $e^{\pm y/2}$ times $h$-periodic functions. For $y\ll0$, no positive integer meets the shrinking support and $U(y)=-e^{y/2}\int V/d$. For $y\to+\infty$, the pole at one gives precisely the subtracted mean by the prime number theorem. These are the boundary conditions used in \S13.
	
	\sub{What parity fixes.}
	For $q=a!$, let $\chi^*$ denote the primitive character inducing $\chi$ and put
	$P(s)=\prod_{\chi\bmod q}L(s,\chi^*)$. By cyclotomic factorization $P=\zeta_{\mathbb Q(\zeta_q)}$ \cite{wash}. The two parities occur $\phi/2$ times each. At $s=-m$, $m\ge0$, the order is
	\[
	b_m=\phi/2-\ind_{\{m=0\}} .
	\]
	Indeed each gamma factor $\Gamma((s+\epsilon_\chi)/2)$ has a pole at its own parity. The functional equation and nonvanishing at $1+m$ force the cancelling zero. The principal primitive factor has a completed pole at zero, giving the single subtraction. For the imprimitive product, deleted Euler factors add at zero one more order for each pair $(\chi,p)$ with $p\mid q$ and $\chi^*(p)=1$. They have no zeros at negative real integers.
	
	\sub{The exact contribution.}
	Keep the constant Taylor row separate. In rows $1,\ldots,N-1$ the primitive trivial-zero part of the logarithmic derivative contributes
	\[
	B_N^{\rm triv}=\sum_{m\ge0}b_m
	\left(\frac{1-(R/(c+m))^N}{m+1/2}-\frac1{c+m}\right).
	\]
	This is the sum of geometric progressions from the poles $1/(s+m)$ at $s=c-Rz$. Each bracket is between zero and $R/((c+m)(m+1/2))$. Consequently $0\le B_N^{\rm triv}\ll\phi\log(2R)$ uniformly in $N$. The trivial zeros give a bounded correction at a fixed stage. They cannot select the upper boundary mode or account for the growing central slope.
	
	\act{25}{Jordan trace}{An elementary density test at the conductor scale}
	For the rest of the proof use the conclusion of \S15. Put $\Delta=|\operatorname{disc}\mathbb Q(\zeta_q)|$. The completed function
	\[
	\Xi(s)=s(s-1)\Delta^{s/2}(2\pi)^{-s\phi/2}\Gamma(s)^{\phi/2}P(s)
	\]
	is entire of order one and symmetric about $1/2$ up to a constant factor. By the paired Hadamard product, writing $A_0=\Xi'/\Xi$,
	\[
	A_0(s)=\sum_{\gamma}^{\rm paired}(s-1/2-\ii\gamma)^{-1}.
	\]
	The multiset counts both signs and the central multiplicity. Indeed pairing the zeros in the centred variable gives a convergent product in its square, and symmetry removes the linear exponential factor \cite{dav,wash}.
	
	\sub{A nonnegative trace.}
	For $B>1/2$, integer $J\ge1$, real $u$, define
	\[
	\mathcal P_J(B,u)=\Re\sum_{j=0}^{J-1}(J-j)[z^j]A_0(1/2+B+\ii u-Bz).
	\]
	Each weight $J-j$ counts the entries of subdiagonal $j$ in a Jordan matrix of size $J$. Equivalently this is the real part of the Frobenius pairing of the analytic Jordan block with $(I-J_J)^{-1}$, where $J_J$ is the shift of \S18. A zero at offset $v=\gamma-u$ contributes
	\[
	K_{B,J}(v)=
	\begin{cases}
		B(1-\Re(1-\ii v/B)^{-J})/v^2,&v\ne0,\\
		J(J+1)/(2B),&v=0 .
	\end{cases}
	\]
	To see this sum $(J-j)\lambda^{j+1}/B$ with $\lambda=(1-\ii v/B)^{-1}$. The term $J\lambda/(1-\lambda)$ is purely imaginary. The remaining term is $-\lambda^2(1-\lambda^J)/(1-\lambda)^2$. Hence $0\le K(v)\le K(0)$, the latter by the original sum. Pairing is legitimate since real parts decay quadratically at infinity.
	
	\sub{Local count.}
	For $T$ large take $B=2$ and $J=\lfloor T/4\rfloor$. If $|v|\le1/T$, then $\Re\lambda^j\ge1/2$ for $1\le j\le J$. Thus $K(v)\gg J^2$. The next page bounds the total trace. This avoids any assumption about the smallest gap between ordinates.
	
	\act{26}{Jordan trace}{Two choices of the Jordan length}
	\sub{Translated count.}
	For $B=2$, $J=\lfloor T/4\rfloor$, $|u|\le2$, expand
	\[
	A_0(s)=\frac1s+\frac1{s-1}+\frac{\log\Delta}{2}
	+\frac{\phi}{2}\big(\psi(s)-\log(2\pi)\big)+P'(s)/P(s)
	\]
	where $\psi=\Gamma'/\Gamma$. The conductor costs $O(J\phi T)$ and the gamma term $O(J\phi)$ by absolute summation of its nonconstant digamma coefficients at the real centre down to $1/2$. The poles cost $O(J+(4/3)^J)$.
	
	For $p\nmid q$ only $n=p^k\equiv1\bmod q$ contribute to $-P'/P$, hence $n>q$. At the centre $\Re s=5/2$,
	\[
	n^{-5/2}\sum_{j<J}\frac{(2\log n)^j}{j!}
	\le n^{-5/2}2^J e^{\log n}=2^J n^{-3/2}.
	\]
	Thus the unramified cost is at most
	\[
	J\phi\,2^J\sum_{n>q}\frac{\log n}{n^{3/2}}
	\ll J\phi\,(1+T)q^{(\log 2)/4-1/2}\ll J\phi ,
	\]
	using $2^J\le q^{(\log 2)/4}$.
	For $p\mid q$ the absolute cost is at most $J\phi\sum_{p\mid q}(\log p)/(\sqrt p-1)\ll J\phi T$. This proves
	\[
	\#\{|\gamma-u|\le 1/T\}\ll\phi\quad (|u|\le2).
	\]
	Finitely many small stages are absorbed by enlarging the constant. With $B=2,J=1$ the same argument gives the unit-interval bound $O(\phi(T+\log(2+|u|)))$ at every height by the classical digamma estimate.
	
	\sub{Central count.}
	Take instead $u=0$, $B=T$, $J=\lfloor T/\log(B/(B-1/2))\rfloor\sim2T^2$. Write $k(v)=K_{B,J}(v)/K_{B,J}(0)$. Every Taylor coefficient of $P'/P$ is nonpositive at this real centre by the ideal Euler product. For $\lambda=B/(B-1/2)$ the pole at one costs at most $\lambda^J\sum_{m\ge1}m\lambda^{-m}/(B-1/2)=4B\lambda^J\le4Bq$. The $1/s$ term costs $O(J)$. The digamma coefficients after the constant are negative, with first absolute moment $B\psi'(1/2)$. Thus its weighted sum is $J\psi(1/2)+O(B)$. Using $\log\Delta\le\phi T$ and $q/\phi\le a\ll T$ gives
	\[
	\sum_\gamma k(\gamma)
	\le\frac{B\log\Delta}{J+1}+O\left(\frac{\phi JB+B^2q}{J^2}\right)
	\le\frac\phi2+O(\phi/T).
	\]
	The finite-stage estimate retains multiplicity, including possible zeros at height zero.
	
	\act{27}{Uniform prefix}{The estimate for all stages and all times}
	For $t=N/R\ge T$ the real prefix per ordinate (both signs counted separately) from row zero through row $N-1$ is
	\[
	f_N(\gamma)=\frac{\Im(1-\ii\gamma/R)^{-N}}{\gamma},\qquad
	f_N(0)=t,\qquad |f_N(\gamma)|\le\min(t,1/|\gamma|).
	\]
	This follows by geometric summation. On $|\gamma|\le1/T$, we have $f_N(\gamma)\le t k(\gamma)+O(T)$. Indeed $1-k(\gamma)\ll(T\gamma)^2$ by the finite sum in \S25, since $1-\Re(1-\ii x)^{-j}\le (j+j^2)x^2/2$. For $|\gamma|\le 2/t$ the error is $O(T^2/t)$. Outside that interval $f_N\le t/2$ and $k\ge1/2$ when $T|\gamma|$ is sufficiently small. Else $|f_N|\ll T$. The counts of \S26 give a central upper bound $(\phi/2+O(\phi/T))t+O(\phi T)$.
	
	From $1/T$ to $1$ the cells of width $1/T$ cost $O(\phi T\log(2T))$ by harmonic summation. Above one, $(1+\gamma^2/R^2)^{-N/2}\ll|\gamma|^{-2}$ by Bernoulli's inequality and $N\ge RT\gg R^2$. Unit intervals then cost $O(\phi T)$ altogether.
	
	\sub{Restoring the arithmetic.}
	In Lemma 1 replace the first character sum by $P'/P$ plus the missing factors. These cost at most $\phi\sum_{p\mid q}\log p/(\sqrt p-1)\ll\phi T$ over the whole prefix. The term at one cancels, $-1/s$ and $-\log\Delta/2$ cost nothing from above. The gamma correction has upper bound $O(\phi\log(2R))$ by \S24 and its constant coefficient. The odd powers $k\ge3$ and the cutoff together cost $O(\phi)$ by absolute convergence at $z=1$ and \S02.
	
	From $-\sum_\chi (L_{\chi^2}^\prime/L_{\chi^2})(2s)$ subtract its principal part $+\kappa/(2s-1)$. The remainder is $O(\phi T)$ on $|z|\le1+1/(8R)$ by \S07, since $\Re(2s)\ge3/4$ and $|\Im(2s)|\ll R$. Its prefix equals its value at one plus $O(\phi TR e^{-t/9})$ by Cauchy's estimate, hence is $O(\phi T)$ for $t\ge T$. The principal part contributes $\kappa t/2$. This proves (11) in that range.
	
	For $t<T$ use $S_{a,N}\le2(r^N-1)\le(N/a)e^{N/(2a)}\ll\phi t$ since $R/(2a)\le7/12$ and $q/\phi\le a$. This also lies within the error of (11). Dividing in the two ranges yields the asserted uniform bound. \hfill$\square$
	\act{28}{Uniform prefix}{A scale without the logarithmic loss}
	For $M_N=N^{-1}\sum_{n=1}^N S_{a,n}$, one positive average gives the stronger uniform estimate
	\[
	M_N\le C\,\frac{\phi N}{R}.\tag{12}
	\]
	There is one absolute constant $C$ for all $a\ge3$ and $N\ge1$. This assertion concerns the average of signed prefixes.
	
	\sub{Proof by the same trace.}
	For $t<T$ average the elementary bound at the end of \S27. Suppose $t\ge T$. Averaging the real contribution per ordinate gives precisely $K_{R,N}(\gamma)/N$ by \S25. Its value lies between zero and
	\[
	\min\left(\frac{N+1}{2R},\,\frac{2}{t\gamma^2}\right)
	\]
	with the first term used at zero. The central $1/T$ interval therefore costs $O(\phi t)$. The other cells through height one cost in total
	$O(\phi T^2 t^{-1}\sum_{k\ge1} k^{-2})=O(\phi t)$.
	Higher unit intervals contribute $O(\phi T/t)$ by \S26.
	
	The terms from the archimedean factors, ramified bases, cutoff and powers of exponent at least three cost at most $O(\phi T)$ from above, by the estimates of \S\S24 and 27 applied to each prefix separately. For the squares use the full prime-power transform in (9) in place of the second character sum. Their positive correction to a prefix of length $n$ is at most
	\[
	\phi\,\mathbb E\sum_{p\le \exp(Y_n/(2R))}\frac{\log p}{p}
	\ll \phi\,\mathbb E(Y_n/R)=\phi n/R,
	\]
	where $Y_n$ has gamma density $g_{n-1}$. Indeed its survival function at $x$ is $e^{-x}\sum_{j<n}x^j/j!$ by integration by parts. Chebyshev's bound gives the displayed inequality, including empty sums. This proves (12).\hfill$\square$
	
	\sub{What can be reversed.}
	Conversely, assuming (12) on any unbounded set of fixed stages implies Dirichlet GRH. Multiply (12) by $N$ and form the series in $z^{N-1}$ of the nonnegative differences. It equals
	\[
	(C\phi/R)\frac{1+z}{(1-z)^3}-\frac{D(z)}{(1-z)^2}.
	\]
	An interior singularity would force a positive real singularity at the first radius. There its principal term would tend to minus infinity as in \S03. Thus Corollary 3 applies. This converse establishes an equivalence. The proof of (12) above uses the arithmetic comparison through \S15.
	\partx{References and attribution}{7}
	\act{29}{Notes}{Comparison and sources}\sub{Relation to other tests.}
	Li's criterion \cite{li} tests sums over zeros. Our test uses the exponential growth of the positive part of finite sums over primes. Adriazola \cite{adr} chooses a shift in a late window. We sample multiples of a prescribed stride with a different weight. See Chen \cite{chen} for spectral tests in the Artin setting. We claim no priority for spectral detection of singularities.
	
	\sub{Acknowledgements.}
	We thank Martin Kesting and Elias Döhrer. We are grateful to our families for their support. We also acknowledge support from the SFB~1294 Associate Programme and the Thuringian Graduate Scholarship.
	
	\sub{Parallel work.}
	We developed our prime windows and cutoffs independently. Liu's parallel work treats interval heights and Laplace convergence \cite[\S3, Lemma 3.1]{liu} and irrational weighting \cite[Theorem 12.3]{liuparallel}. His Theorem 1.1 in \cite{liu} includes Dirichlet GRH. We assume the two-interval case of his Theorem 2.1 and use lattice inversion to recover the first row in which each prime enters.
	
	\sub{Editions and attribution.}
	The two prime tests and the five figures are adapted from the first edition of \emph{Opera} \cite{opera} by Karl Spencer-Buff and Michael K\"orner, released under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The reflected trace also appears in \emph{Quartett} \cite{quartet}. The illustrations are models. In \S08 the Cauchy prefactor is corrected to $r_0^{-n}$ with the arc factor $r_0$. This bounded factor leaves the estimate unchanged.
	
	\begingroup\small\setlength{\parskip}{1pt}
	\renewcommand{\refname}{References}
	\bibliographystyle{abbrv}
	\bibliography{Opera}
	\endgroup
\end{document}